\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{A lower bound of 149 for nine separated subset sums}
\author{Aafi Khan Malek\\ \small Independent researcher, Ahmedabad, India\\
\small\href{mailto:aafimalek2032@gmail.com}{\texttt{aafimalek2032@gmail.com}}}
\date{28 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that nine positive real weights whose subset sums are pairwise at
least one apart have largest weight at least $149$. This answers the
nine-weight instance of the lower-bound question raised by Notik. Harper's
vertex-isoperimetric theorem forces two overlapping intervals of consecutive
subset-sum ranks. On their union, rounding the weights down preserves the
rank differences. Every collision between rounded subset sums would have
a translate inside this union. This gives a contradiction to the known
integer optimum $161$. The exact real optimum remains undetermined.
\end{abstract}

\begin{theorem}
Let $x_1<\cdots<x_9$ be positive real numbers, and set
$s(A)=\sum_{i\in A}x_i$ for $A\subseteq[9]$. If
$|s(A)-s(B)|\ge1$ whenever $A\ne B$, then $x_9\ge149$.
\end{theorem}

\begin{proof}
Write $M=x_9$, assume $M<149$, and rank the subset sums in increasing
order, starting at rank $1$. The rank of $A$ is $r(A)$. An edge of
the binary cube changes a single coordinate $i$, so its rank
length is at most $\lfloor x_i\rfloor$. This follows by summing
unit lower bounds on consecutive gaps. Every edge then has rank
length at most $148$; for $i\le8$ the bound is at most $147$,
since separation of the singleton sums gives $x_i\le M-1<148$.

\paragraph{A saturated cut.}
Let $P$ be the vertices of ranks at most $158$. Harper's
vertex-isoperimetric theorem \cite{harper} gives at least $148$
vertices outside $P$ adjacent to $P$. To compute this number,
use the initial segment of size $158$ in the simplicial order
(cardinality then lexicographic order). It consists of all $130$
sets of size at most three and the first $28$ four-element sets.
Of the latter, $21$ contain $1,2$; the other seven contain $1,3$
with suffix pairs
\[
 45,\ 46,\ 47,\ 48,\ 49,\ 56,\ 57 .
\]
The external boundary contains the $126-28$ remaining four-sets
and the upper shadow of the selected four-sets. The shadow has
$35$ five-sets containing $1,2$, $10$ without $2$ containing
$1,3,4$, and $5$ without $2,4$ containing $1,3$ and at least one
of the pairs $56,57$. These account for the full shadow, so
the external boundary of the initial segment has size $148$.
By the edge rank bound every external neighbor of $P$ has rank
in $[159,306]$. All $148$ of those positions must therefore be
external neighbors. Rank $306$ can be adjacent to a rank in $P$
only via rank $158$, and the edge changes coordinate $9$.
In particular, $M=148+\delta$ with $0\le\delta<1$.

\paragraph{Critical intervals.}
Call an interval between the sums at the endpoints of a
coordinate-$9$ edge critical if their ranks differ by $148$.
Write its real endpoints as $b,b+M$. It contains $149$ consecutive
sums. The gaps have total excess $\delta$ over unit spacing.
Thus for two sums in this interval with positive rank difference $d$,
their positive real difference lies in $[d,d+\delta]$.

Project those $149$ vertices to the eight-cube by deleting
coordinate $9$. Exactly the endpoints have a repeated projection:
any two different lifts of the same vertex differ by $M$, the entire
length of the interval. So the projection has $148>128$ vertices.
In each coordinate direction $i\le8$, the projected vertices
contain an edge, since the matching in that direction consists of
$128$ pairs. Lifting both endpoints inside the critical interval,
their positive real difference is either $x_i$ or $M-x_i$;
$M+x_i$ is too large. The fractional part of either difference is
at most $\delta$. Put $a_i=\lfloor x_i\rfloor$ and
$\theta_i=x_i-a_i$. If the difference is $M-x_i$ and
$\theta_i>\delta$, its fractional part is
$1+\delta-\theta_i>\delta$, a contradiction. Hence every
$\theta_i$ lies in $[0,\delta]$, including $\theta_9=\delta$.

Write $a(A)=\sum_{i\in A}a_i$. For \emph{any} lifted
projected edge, the positive real difference $x_i$ or $M-x_i$
has integer part $a_i$ or $148-a_i$, respectively, and this
integer part equals the positive difference of the rounded sums
in the corresponding orientation. It also equals the positive rank
difference by critical spacing. Thus $r(A)-a(A)$ agrees at
the two lifted vertices. It agrees at the two endpoints of the
critical interval too, since their rank and rounded-sum
differences are both $148$.

The projection is connected. In fact it consists precisely of
the eight-cube vertices with sums in $[b-M,b+M]$.
To move from a projected vertex to any given target, change only
coordinates on which they differ. As long as a required addition
and a required deletion both remain, add one if the current sum
is at most $b$, and delete one otherwise. Each move stays in
the slab since each weight is at most $M$. When only one type
of move remains, move monotonically to the target. This constructs
a path. Together with the edge joining the two lifts of the
repeated projection, connectivity now makes $r(A)-a(A)$
constant across the critical interval.

\paragraph{Centering a collision.}
The saturated cut supplies the critical interval of ranks
$[158,306]$. Complementing all subsets reverses ranks by
$r\mapsto513-r$, so the critical interval of ranks $[207,355]$
has the same property. The intervals overlap and their constants
$r-a$ therefore coincide. Throughout the central rank interval
$[158,355]$, the rounded sums form a strictly increasing consecutive
sequence of integers. Write $T=\sum_i a_i$. Its endpoints have
rounded sums $T/2-197/2$ and $T/2+197/2$, since their
ranks differ by $197$ and they are complements.

Suppose two distinct subsets have the same rounded sum. Cancel
their intersection, obtaining disjoint subsets $A,B$ with
$a(A)=a(B)=u$. The unused coordinates have rounded total
$T-2u$. Order these coordinates arbitrarily and take the
prefix whose sum is nearest to $(T-2u)/2$ (the empty prefix
is allowed). The two adjacent prefix sums straddling that
midpoint differ by at most $148$, so some prefix $V$ is
within $74$ of it. Therefore $A\cup V$ and $B\cup V$ have
a common rounded sum in $[T/2-74,T/2+74]$.
For any subset, its real sum differs from its rounded sum by
a value in $[0,9)$. The margin $197/2-74=24.5$ exceeds $9$;
both translated real sums lie strictly between the real sums at
ranks $158$ and $355$. This contradicts injectivity of rounded
sums on the central interval.

Hence all $512$ rounded sums are distinct. Since each $x_i$ is at
least one by comparison with the empty sum, this supplies nine
distinct positive integers of maximum $148$ with distinct subset
sums. The exact integer optimum is $161$ \cite[Table 5]{bm},
a contradiction.
\end{proof}

\paragraph{Scope and reproducibility.}
The bound $149$ for nine weights was raised in
Notik \cite[Section 7, item 4]{notik}; it is weaker than
determining the exact optimum, and does not settle the conjecture
for all $n\ge6$. The companion script independently checks the boundary count and
the classical witness of maximum 161. The written proof cites the
published integer optimum. Separately, the
\href{https://github.com/Aafimalek/novel-discoveries/tree/76beffd491584923083c1c3d8f2abe637dde12a3/nine-separated-subset-sums/verification/lean-real-149}{Lean 4.36.0 development}
checks the full real statement, including the real-to-integer
reduction and every required integer exclusion. The final theorem
\texttt{separated\_nine\_at\_least\_149} has no input beyond positivity
and unit separation, and its axiom audit reports only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The frozen source closure makes the proof replayable; the development
was checked in its pinned Lean/Mathlib environment. A fresh build of every
module from the extracted archive remains to be run. This does not
determine the exact real optimum, and the paper has not been peer
reviewed.

\paragraph{Contributions and AI disclosure.}
Aafi Khan Malek selected and directed the research project and requested
the repository and verification workflow. ChatGPT assisted with the
literature search, proof development, manuscript, and verification
script. Codex checked the submission build and prepared the source archive.

\end{document}